\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\cost}{\mathrm{cost}}
\newcommand{\dd}{\,\mathrm{d}}

\title{Online Routing Against the Dynamic System Optimum\\ on Two Parallel Links:\\ The Competitive Ratio Is $e/(e-1)$}
\hypersetup{pdftitle={Online Routing Against the Dynamic System Optimum on Two Parallel Links: The Competitive Ratio Is e/(e-1)},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Traffic arrives over time at the entrance of two parallel links. The fast link has limited capacity and a point queue; the slow link takes longer by a fixed detour $\delta$ and has ample capacity. Every particle is sent to one of the links on arrival, by a router that knows the inflow only up to the present. We compare the cost of the router, which is the total waiting time plus the total detour time, with the clairvoyant dynamic system optimum, which knows the whole inflow in advance. We show that the best possible competitive ratio is exactly $e/(e-1)\approx1.582$. The upper bound holds for every locally integrable inflow and is attained by an explicit deterministic rule: each unit of excess inflow carries a clock that advances with the cumulative inflow since its arrival, and is charged to the slow link at the ski-rental rate of this clock. The lower bound also holds for randomized rules, already on single bursts of demand just above capacity. We also give a closed formula for the clairvoyant optimum: it is the integral over time of the largest backlog that the inflow of the last $\delta$ time units alone can build up. The same ratio is exact for a fluid version of single-machine scheduling with rejection, in which waiting work costs $1$ per unit and time and work can be rejected at any time at a fixed cost per unit. The lower bound for routing on bursts is machine-checked in Lean~4.
\end{abstract}

\section{Introduction}

A burst of demand above the capacity of a fast road can wait in the queue of that road or take a longer road at once. Waiting is the better choice if the burst ends soon, since the queue then drains at no further cost. A detour is the better choice if the burst goes on. A router that sees the demand only up to the present does not know which case it is in.

We study this question in the smallest network in which it occurs, with flows over time and a deterministic point queue. Two parallel links lead from an origin to a destination. Link~1 has free-flow time $\tau\ge0$ and capacity $\nu>0$, and link~2 has free-flow time $\tau+\delta$ with $\delta>0$ and enough capacity for the whole inflow. Particles arrive at rate $u(t)$ and are sent to one of the links on arrival. The cost of a routing is the time lost against free flow on link~1, that is, the total waiting time in the queue of link~1 plus $\delta$ times the amount sent to link~2. The benchmark is the \emph{dynamic system optimum}: the smallest cost of any routing, chosen with full knowledge of $u$.

\paragraph{Results.}
An online rule has competitive ratio $c$ if its cost is at most $c$ times the optimum for every inflow.

\begin{itemize}
\item \emph{Upper bound} (Theorem~\ref{thm:upper}). An explicit deterministic online rule costs at most $\frac{e}{e-1}$ times the optimum for every locally integrable inflow.
\item \emph{Lower bound} (Theorem~\ref{thm:lower}). For every $\eps>0$, no online rule, deterministic or randomized, has a ratio below $\frac e{e-1}-\eps$ on single bursts of demand slightly above capacity.
\item \emph{Optimum} (Theorem~\ref{thm:opt}). With $N(t)=\int_0^t(u-\nu)$, the optimum is
\[
\int_0^\infty\ \max_{\max(t-\delta,0)\le s\le t}\big(N(t)-N(s)\big)\dd t .
\]
\item \emph{Scheduling} (Corollary~\ref{cor:sched}). In a fluid version of single-machine scheduling with rejection, where work may be rejected at any time, the best ratio is $\frac e{e-1}$ as well.
\end{itemize}

Table~\ref{tab:bounds} puts the results next to the bounds known to us.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Setting & Previous best bound & This paper\\
\midrule
two parallel links, point queue & none known to us & exactly $e/(e-1)$\\
scheduling with rejection, fluid work & none known to us & exactly $e/(e-1)$\\
scheduling with rejection, unit jobs, & lower bound $e/(e-1)$ \cite{bunde}, & \\
\quad equal rejection costs & upper bound $2$ \cite{bunde} & \\
\bottomrule
\end{tabular}
\caption{Competitive ratios against the clairvoyant optimum.}
\label{tab:bounds}
\end{table}

\paragraph{Idea.}
This is a rent-or-buy problem with a queue, and the answer is the constant of fractional ski rental. The excess inflow above capacity is split into cohorts by arrival time, and free capacity is credited to the most recent cohort first. In this accounting a cohort that arrives at time $\theta$ is served after some time $L(\theta)$, and the optimum pays $\min(L(\theta),\delta)$ per unit of it. A router could apply ski rental to the age of each cohort. The required rate of detours can then exceed the inflow, for instance when the inflow stops, and particles that are already in the queue cannot be rerouted. We therefore let the clock of a cohort advance at rate $u(t)/\nu$ instead of rate $1$. This clock has three useful properties. It is never behind the age of a cohort that still waits, it agrees with the age at the moment of service, and the total rate of detours that it demands never exceeds the inflow. The lower bound follows a burst of unknown length and turns the requirement on the rule into a differential inequality, which has no admissible solution below $e/(e-1)$.

\paragraph{Related work.}
Online routing over capacity-constrained parallel networks has been studied in a static model, with worst-case limits of deterministic rules, in~\cite{jalota}. Flow time on a single machine with rejection penalties, where jobs may be rejected at any time, is treated in~\cite{bunde,chan}. For unit jobs with equal rejection costs, a lower bound of $e/(e-1)$ and an upper bound of $2$ are given in~\cite{bunde}. To our knowledge, the ratio for the two-link problem and for the fluid problem has not been stated before.

\paragraph{Scope.}
The cost counts waiting and detours and leaves out the free-flow part $\tau\int u$, which is the same for every routing. For $\tau=0$ it is the total travel time. For $\tau>0$ the upper bound holds for the total travel time too, since adding the same amount to both sides only lowers a ratio above~$1$; the lower bound is a statement about the cost without this part. The network has two links, and the slow link has no queue.

\section{Model}\label{sec:model}

\paragraph{Units.}
We measure time in units of $\delta$, so $\delta=1$ from here on. Formulas in general units follow by scaling.

\paragraph{Inflow.}
An \emph{inflow} is a measurable function $u:[0,\infty)\to[0,\infty)$ that is integrable on bounded intervals. It may go on forever. We write
\[
U(t)=\int_0^tu,\qquad N(t)=U(t)-\nu t,\qquad e(t)=\max(u(t)-\nu,0).
\]
Both $U$ and $N$ are absolutely continuous on bounded intervals, and $e$ is the \emph{excess}. Equalities between rates are meant for almost every time.

\paragraph{Routings.}
A \emph{routing} of $u$ is a measurable function $y$ with $0\le y\le u$; $y(t)$ is the rate sent to link~2, and $u-y$ enters link~1. The queue at the entrance of link~1 grows at rate $u-y-\nu$ while it is positive and at rate $\max(u-y-\nu,0)$ while it is empty. Starting empty, it is the reflection of $X(t)=N(t)-\int_0^ty$ at zero,
\begin{equation}\label{eq:queue}
Q(t)=\max_{0\le s\le t}\big(X(t)-X(s)\big).
\end{equation}
Since $X$ is absolutely continuous, so is $Q$. A particle that enters link~1 at time $t$ leaves it at time $t+\tau+Q(t)/\nu$. For almost every $t$ we have $QQ'=Q\,(u-y-\nu)$, hence
\[
\int_0^t\frac{Q}{\nu}(u-y)=\int_0^tQ+\frac{Q(t)^2}{2\nu}.
\]
As the queue falls at rate at most $\nu$, we have $Q(t)^2/(2\nu)\le\int_t^\infty Q$. So the total waiting time $\int_0^\infty\frac Q\nu(u-y)$ equals $\int_0^\infty Q$, whether finite or not, and the total travel time is $\tau\int_0^\infty u+\cost(y)$ with
\[
\cost(y)=\int_0^\infty Q(t)\dd t+\int_0^\infty y(t)\dd t\ \in[0,\infty].
\]

\paragraph{Relaxed routings.}
It is convenient to allow more freedom: particles may also leave the queue for link~2 later, at any time and in any amount. A \emph{relaxed routing} of $u$ consists of nondecreasing functions $Z,P:[0,\infty)\to[0,\infty)$ with $Z(0)=P(0)=0$ such that
\[
P(t)-P(s)\le\nu(t-s)\quad(0\le s\le t),\qquad Q(t):=U(t)-Z(t)-P(t)\ge0 .
\]
Here $Z(t)$ is the amount sent to link~2 up to time $t$, $P(t)$ the amount served by link~1, and $Q(t)$ the amount that waits. Its cost is $\int_0^\infty Q+\lim_{t\to\infty}Z(t)$. Jumps of $Z$ are allowed. For $0\le s\le t$ the definition and $Q(s)\ge0$ give
\begin{equation}\label{eq:basic}
Q(t)\ \ge\ N(t)-N(s)-\big(Z(t)-Z(s)\big).
\end{equation}
Every routing $y$ is a relaxed routing of the same cost, with $Z(t)=\int_0^ty$ and $P(t)=U(t)-Z(t)-Q(t)=\nu t+\min_{[0,t]}X$. Indeed, for $r\ge s$ we have $X(r)\ge X(s)-\nu(r-s)$, so $\nu t+\min_{[0,t]}X$ is nondecreasing, and $\min_{[0,t]}X$ is nonincreasing, so $P(t)-P(s)\le\nu(t-s)$.

\paragraph{Optimum and online rules.}
The \emph{dynamic system optimum} $\OPT(u)\in[0,\infty]$ is the infimum of $\cost(y)$ over all routings $y$ of $u$. An \emph{online rule} assigns to each inflow $u$ a routing $y_u$ such that $u=\tilde u$ almost everywhere on $[0,T]$ implies $y_u=y_{\tilde u}$ almost everywhere on $[0,T]$. An online rule for the relaxed problem assigns relaxed routings, and $u=\tilde u$ almost everywhere on $[0,T)$ implies that $Z,P$ agree on $[0,T)$. Each online rule is an online rule for the relaxed problem. A \emph{randomized} rule is a family of online rules, indexed by the outcomes $\omega$ of a probability space, for which $(\omega,t)\mapsto Z_\omega(t),P_\omega(t)$ are measurable for each inflow; its cost is the expected cost. A rule has \emph{competitive ratio} $c$ on a set of inflows if its cost is at most $c\cdot\OPT(u)$ for every $u$ in the set. For $\OPT(u)=\infty$ this is no condition; Remark~\ref{rem:horizon} gives a statement with content for such inflows.

\section{The cohorts of the excess}\label{sec:cohorts}

Consider the system in which nothing is sent to link~2 and spare capacity serves the most recent excess first. The excess that arrives at time $\theta$ waits until the net inflow $N$ falls below its level $N(\theta)$. This motivates the following definitions, which do not refer to any routing. For $t\ge0$ let
\[
A_t=\{\theta\in[0,t]:\ N(x)\ge N(\theta)\text{ for all }x\in[\theta,t]\},
\]
the arrival times that are \emph{alive} at time $t$, and for $\theta\ge0$ let
\[
L(\theta)=\sup\{\ell\ge0:\ N(x)\ge N(\theta)\text{ for all }x\in[\theta,\theta+\ell]\}\in[0,\infty].
\]
By continuity of $N$, $\theta\in A_t$ if and only if $\theta\le t\le\theta+L(\theta)$ (and $t<\infty$). The set $\{(\theta,t):\theta\in A_t\}$ is closed, since $\min_{[\theta,t]}N$ is continuous in $(\theta,t)$. So $L$ is measurable and all integrals below are integrals of measurable functions.

\begin{lemma}\label{lem:alive}
For $0\le s\le t$,
\[
\int_s^te(\theta)\ind[\theta\in A_t]\dd\theta=N(t)-\min_{[s,t]}N .
\]
\end{lemma}

\begin{proof}
Let $M(\theta)=\min_{[\theta,t]}N$ for $\theta\in[s,t]$. This function is nondecreasing with $M(t)=N(t)$. For $\theta<\theta'$ either $M(\theta)=M(\theta')$ or $M(\theta)=N(x)$ for some $x\in[\theta,\theta']$, and in the second case
\[
0\le M(\theta')-M(\theta)\le N(\theta')-N(x)\le\int_\theta^{\theta'}|N'| .
\]
So $M$ is absolutely continuous and $N(t)-M(s)=\int_s^tM'$. Let $\theta\in(s,t)$ be a point at which $M$ and $N$ are differentiable and $N'(\theta)=u(\theta)-\nu$; almost every $\theta$ is such a point.

If $\theta\notin A_t$, then $N(\theta)>M(\theta)$. By continuity $N>M(\theta)$ near $\theta$, so $M$ is constant near $\theta$ and $M'(\theta)=0$.

If $\theta\in A_t$, then $N(\theta)=M(\theta)$. The function $N-M$ is nonnegative and vanishes at $\theta$, so its derivative there is zero and $M'(\theta)=u(\theta)-\nu$. Since $M$ is nondecreasing, this is nonnegative, hence equal to $e(\theta)$.

Together $M'=e\,\ind[\,\cdot\in A_t]$ almost everywhere.
\end{proof}

\begin{lemma}\label{lem:queue}
Let $y$ be a routing, and let $\varphi(\theta,t)\in[0,1]$ be defined for $\theta\in A_t$ and measurable, such that for all $0\le s\le t$
\begin{equation}\label{eq:moved}
\int_s^ty(x)\dd x\ \ge\ \int_s^te(\theta)\ind[\theta\in A_t]\big(1-\varphi(\theta,t)\big)\dd\theta .
\end{equation}
Then the queue of $y$ satisfies $Q(t)\le\int_0^te(\theta)\ind[\theta\in A_t]\varphi(\theta,t)\dd\theta$ for all $t$.
\end{lemma}

\begin{proof}
For $s\le t$, Lemma~\ref{lem:alive} gives $N(t)-N(s)\le\int_s^te(\theta)\ind[\theta\in A_t]\dd\theta$. Subtracting~\eqref{eq:moved},
\[
X(t)-X(s)=N(t)-N(s)-\int_s^ty\ \le\ \int_s^te(\theta)\ind[\theta\in A_t]\varphi(\theta,t)\dd\theta\ \le\ \int_0^te(\theta)\ind[\theta\in A_t]\varphi(\theta,t)\dd\theta .
\]
Take the maximum over $s$ and use~\eqref{eq:queue}.
\end{proof}

\section{The clairvoyant optimum}\label{sec:opt}

\begin{theorem}\label{thm:opt}
For every inflow $u$, with values in $[0,\infty]$,
\[
\OPT(u)=\int_0^\infty D(t)\dd t=\int_0^\infty e(\theta)\min(L(\theta),1)\dd\theta,
\qquad D(t)=\max_{\max(t-1,0)\le s\le t}\big(N(t)-N(s)\big).
\]
The optimum is attained by the routing $y^*=e\,\ind[L>1]$, which sends excess to link~2 on arrival exactly if it would stay alive for more than one time unit. No relaxed routing of $u$ has a smaller cost.
\end{theorem}

\begin{proof}
\emph{The two integrals agree.} By Lemma~\ref{lem:alive}, $D(t)=\int_{\max(t-1,0)}^te(\theta)\ind[\theta\in A_t]\dd\theta$. By Tonelli's theorem,
\[
\int_0^\infty D(t)\dd t=\int_0^\infty e(\theta)\,\big|\{t:\theta\le t\le\theta+1,\ t\le\theta+L(\theta)\}\big|\dd\theta=\int_0^\infty e(\theta)\min(L(\theta),1)\dd\theta .
\]

\emph{Lower bound.} Let a relaxed routing be given, with $Z$ and $Q$ as in Section~\ref{sec:model}. For $t\ge0$ and $\max(t-1,0)\le s\le t$, \eqref{eq:basic} and the monotonicity of $Z$ give
\[
N(t)-N(s)\le Q(t)+Z(t)-Z(s)\le Q(t)+Z(t)-Z(\max(t-1,0)) .
\]
So $D(t)\le Q(t)+Z(t)-Z(\max(t-1,0))$. Integrate over $[0,T]$ with $T\ge1$. As $Z(0)=0$,
\[
\int_0^T\big(Z(t)-Z(\max(t-1,0))\big)\dd t=\int_0^TZ-\int_0^{T-1}Z=\int_{T-1}^TZ\le Z(T),
\]
and therefore $\int_0^TD\le\int_0^TQ+Z(T)$. Let $T\to\infty$: the cost of the relaxed routing is at least $\int_0^\infty D$.

\emph{Upper bound.} The function $y^*$ is measurable with $0\le y^*\le e\le u$, so it is a routing. Put $\varphi(\theta,t)=\ind[L(\theta)\le1]$. Then~\eqref{eq:moved} holds, because $\int_s^ty^*=\int_s^te(\theta)(1-\ind[L(\theta)\le1])\dd\theta$ is at least the same integral restricted to $A_t$. Lemma~\ref{lem:queue} and Tonelli's theorem give
\[
\int_0^\infty Q\ \le\ \int_0^\infty e(\theta)\ind[L(\theta)\le1]\,|\{t:\theta\le t\le\theta+L(\theta)\}|\dd\theta=\int_0^\infty e(\theta)\ind[L(\theta)\le1]L(\theta)\dd\theta .
\]
Adding $\int y^*=\int e\,\ind[L>1]$ gives $\cost(y^*)\le\int e\min(L,1)$.

Since every routing is a relaxed routing of the same cost, the two bounds prove the theorem.
\end{proof}

In general units $D(t)$ is the maximum over $\max(t-\delta,0)\le s\le t$, and the second integrand is $e(\theta)\min(L(\theta),\delta)$. The number $D(t)$ is the queue that would stand at time $t$ if link~1 received the whole inflow and had been empty at time $t-\delta$.

\section{The online rule}\label{sec:upper}

Let
\[
g(x)=\begin{cases}\dfrac{e^x}{e-1}&0\le x<1,\\[2mm]0&x\ge1,\end{cases}
\qquad
G(x)=\int_0^xg=\min\Big(\frac{e^x-1}{e-1},1\Big),\qquad S=1-G .
\]
Here $S(x)$ is the fraction of a cohort that is still meant to wait when its clock shows $x$. At clock $1$ nothing is left. The \emph{clock} of the cohort $\theta$ at time $t\ge\theta$ is
\[
\kappa_\theta(t)=\frac{U(t)-U(\theta)}\nu .
\]
It advances at rate $u(t)/\nu$: faster than time while the inflow is above capacity, slower below it, and it stands still while there is no inflow.

\paragraph{The rule.}
At time $t$ send to link~2 the rate
\begin{equation}\label{eq:rule}
r(t)=\frac{u(t)}\nu\int_0^te(\theta)\,\ind[\theta\in A_t]\,g(\kappa_\theta(t))\dd\theta .
\end{equation}
This formula defines the rule for every inflow, with no equation to be solved. The right-hand side depends on $u$ on $[0,t]$ only. The integral is at most $\frac e{e-1}U(t)$, so it is finite, and $r$ is measurable by Tonelli's theorem. The rule needs to know $\nu$ and $\delta$. In general units the clock is $(U(t)-U(\theta))/(\nu\delta)$ and the prefactor in~\eqref{eq:rule} is $u(t)/(\nu\delta)$. By~\eqref{eq:rule} the rule can also be read as follows: each particle that arrives at time $t$ takes link~2 with probability $r(t)/u(t)$, which is the same for all of them.

\begin{lemma}\label{lem:clock}
Let $\theta\in A_t$. Then $\kappa_\theta(t)\ge t-\theta$. If $L(\theta)<\infty$, then $\kappa_\theta(\theta+L(\theta))=L(\theta)$, and if $L(\theta)=\infty$, then $\kappa_\theta(t)\to\infty$ as $t\to\infty$.
\end{lemma}

\begin{proof}
Since $U(t)=N(t)+\nu t$, we have $\kappa_\theta(t)=t-\theta+(N(t)-N(\theta))/\nu$, and $N(t)\ge N(\theta)$ for $\theta\in A_t$. This gives the first and the third claim. If $L(\theta)<\infty$, then $N\ge N(\theta)$ on $[\theta,\theta+L(\theta)]$, and there are points arbitrarily close to the right of $\theta+L(\theta)$ at which $N<N(\theta)$. By continuity $N(\theta+L(\theta))=N(\theta)$.
\end{proof}

\begin{lemma}\label{lem:feasible}
For every inflow, $0\le r(t)\le u(t)$ for all $t$. So $r$ is a routing.
\end{lemma}

\begin{proof}
Fix $t$. The function $\theta\mapsto\nu\,G(\kappa_\theta(t))$ is absolutely continuous on $[0,t]$, as $G$ is Lipschitz continuous and $U$ is absolutely continuous. Its derivative is $-u(\theta)g(\kappa_\theta(t))$ for almost every $\theta$. This is the chain rule at the points with $\kappa_\theta(t)\ne1$. The points with $\kappa_\theta(t)=1$ form an interval, possibly empty or a single point, on which $U$ is constant; there both the derivative and $u$ vanish almost everywhere. Since $G(\kappa_t(t))=G(0)=0$ and $e\le u$,
\[
\int_0^te(\theta)\ind[\theta\in A_t]g(\kappa_\theta(t))\dd\theta\ \le\ \int_0^tu(\theta)g(\kappa_\theta(t))\dd\theta=\nu\,G(\kappa_0(t))\ \le\ \nu .
\]
Insert this into~\eqref{eq:rule}.
\end{proof}

The lemma covers all special situations at once. Cohorts whose clocks agree have no inflow between them. A cohort whose clock has passed $1$ has $g=0$ and sends nothing. While there is no inflow all clocks stand still and $r=0$.

\begin{theorem}\label{thm:upper}
For every inflow $u$ the routing $r$ of~\eqref{eq:rule} satisfies
\[
\cost(r)\ \le\ \frac e{e-1}\,\OPT(u).
\]
\end{theorem}

\begin{proof}
\emph{Moved amounts.} Let $\theta\ge0$ and $\theta\le t$. As in the proof of Lemma~\ref{lem:feasible}, now in the variable $x$,
\begin{equation}\label{eq:chain}
\int_\theta^t\frac{u(x)}\nu\,g(\kappa_\theta(x))\dd x=G(\kappa_\theta(t)).
\end{equation}
Let $s\le t$. If $\theta\in A_t$, then $\theta\in A_x$ for all $x\in[\theta,t]$. So by Tonelli's theorem and~\eqref{eq:chain},
\[
\int_s^tr(x)\dd x\ \ge\ \int_s^te(\theta)\ind[\theta\in A_t]\int_\theta^t\frac{u(x)}\nu g(\kappa_\theta(x))\dd x\dd\theta=\int_s^te(\theta)\ind[\theta\in A_t]\,G(\kappa_\theta(t))\dd\theta .
\]
This is~\eqref{eq:moved} with $\varphi(\theta,t)=S(\kappa_\theta(t))$, and Lemma~\ref{lem:queue} gives
\[
Q(t)\le\int_0^te(\theta)\ind[\theta\in A_t]S(\kappa_\theta(t))\dd\theta .
\]

\emph{Cost per cohort.} Integrate the last bound over $t$ and the formula~\eqref{eq:rule} over $t$, and change the order of integration in both. Then
\[
\cost(r)\le\int_0^\infty e(\theta)\,(w(\theta)+m(\theta))\dd\theta,
\]
where
\[
w(\theta)=\int_{\{a\ge0:\,a\le L(\theta)\}}S(\kappa_\theta(\theta+a))\dd a,\qquad
m(\theta)=\int_{\{t\ge\theta:\,t\le\theta+L(\theta)\}}\frac{u(t)}\nu g(\kappa_\theta(t))\dd t .
\]
Put $\ell=\min(L(\theta),1)$. By Lemma~\ref{lem:clock} the clock is at least the age $a$, $S$ is nonincreasing, and $S=0$ on $[1,\infty)$; so $w(\theta)\le\int_0^\ell S(a)\dd a$. By~\eqref{eq:chain} and Lemma~\ref{lem:clock}, $m(\theta)=G(L(\theta))$ if $L(\theta)<\infty$ and $m(\theta)=1$ otherwise; in both cases $m(\theta)=G(\ell)$. Hence
\[
w(\theta)+m(\theta)\ \le\ \int_0^\ell\frac{e-e^a}{e-1}\dd a+\frac{e^\ell-1}{e-1}=\frac{e\ell-(e^\ell-1)+(e^\ell-1)}{e-1}=\frac e{e-1}\,\ell .
\]
So $\cost(r)\le\frac e{e-1}\int_0^\infty e(\theta)\min(L(\theta),1)\dd\theta$, and the integral is $\OPT(u)$ by Theorem~\ref{thm:opt}.
\end{proof}

\begin{remark}\label{rem:horizon}
If demand exceeds capacity forever, $\OPT(u)$ can be infinite. The theorem still has content for such inflows. For $T>0$ let $u_T=u$ on $[0,T)$ and $u_T=0$ afterwards. As $u_T$ has finite total mass, which could all be sent to link~2, $\OPT(u_T)<\infty$. The rule behaves in the same way on $u$ and on $u_T$ up to time $T$, so its cost on $u$ up to time $T$ satisfies
\[
\int_0^TQ+\int_0^Tr\ \le\ \frac e{e-1}\,\OPT(u_T)\qquad\text{for every }T .
\]
\end{remark}

\section{The lower bound}\label{sec:lower}

\begin{theorem}\label{thm:lower}
Let $\rho>0$, and let $c$ be the competitive ratio of an online rule, deterministic or randomized, on the bursts
\[
u_T(t)=\begin{cases}(1+\rho)\nu&t<T,\\ v&t\ge T,\end{cases}\qquad T>0 .
\]
\begin{enumerate}
\item[(a)] If $v=\rho\nu$ and $\rho<1$, then $c\ge(1-\rho)\,\dfrac e{e-1}$.
\item[(b)] If $v=0$, then $c\ge\dfrac1{1+\rho}\cdot\dfrac e{e-1}$.
\end{enumerate}
Both bounds also hold for online rules for the relaxed problem.
\end{theorem}

In family (a) the inflow never drops by more than $\nu$, and in family (b) the total inflow is finite. With $\rho\to0$, Theorems~\ref{thm:upper} and~\ref{thm:lower} show that $e/(e-1)$ is the smallest competitive ratio on all inflows, for deterministic and for randomized rules.

\begin{proof}
We measure amounts in units of $\rho\nu\delta$. Then $\delta=1$, $\nu=1/\rho$, and the excess of a burst is $1$. It is enough to treat online rules for the relaxed problem.

\emph{The optimum.} For $t\le T$ we have $N(t)=t$ and $D(t)=\min(t,1)$, so
\[
\int_0^TD=O(T):=\begin{cases}T^2/2&T\le1,\\T-1/2&T>1.\end{cases}
\]
For $t=T+x$ with $x>0$ the net inflow falls at a rate $q$, with $q=\nu-1$ in case (a) and $q=\nu$ in case (b). Since $N$ rises up to $T$ and falls afterwards, $D(T+x)=\max(N(T+x)-N(\max(T+x-1,0)),0)$ for $x\le1$ and $D(T+x)=0$ for $x>1$. If $T\le1$, then $D(T+x)\le\max(T-qx,0)$ and $\int_T^\infty D\le T^2/(2q)=O(T)/q$. If $T>1$, then $D(T+x)\le\max(1-x-qx,0)$ and $\int_T^\infty D\le\frac1{2(1+q)}\le O(T)/q$, as $O(T)\ge1/2$. By Theorem~\ref{thm:opt},
\begin{equation}\label{eq:lambda}
\OPT(u_T)\le\lambda\,O(T),\qquad \lambda=1+\frac1q=\begin{cases}1/(1-\rho)&\text{in case (a)},\\1+\rho&\text{in case (b)}.\end{cases}
\end{equation}

\emph{The path of the rule.} Let $u_\infty=(1+\rho)\nu=\nu+1$ for all times, and let $Z_\omega,Q_\omega$ belong to the relaxed routing that the rule chooses on $u_\infty$ for the outcome $\omega$. On $u_T$ the rule follows the same path on $[0,T)$. As $0\le Z_\omega(t)\le U(t)=(\nu+1)t$, the mean $\bar Z(t)=\E Z_\omega(t)$ exists; it is nondecreasing and bounded on bounded intervals. By~\eqref{eq:basic} with $s=0$, $Q_\omega(t)\ge t-Z_\omega(t)$. Put
\[
W(t)=t-\bar Z(t),\qquad F(T)=\int_0^TW(t)\dd t .
\]
The cost on $u_T$ is at least $\int_0^TQ_\omega+Z_\omega(x)$ for every $x<T$. Take expectations, use Fubini's theorem, and let $x\to T$. At every $T$ at which $\bar Z$ is continuous, which excludes at most countably many $T$, the expected cost on $u_T$ is at least
\[
F(T)+\bar Z(T)=F(T)+T-W(T).
\]
Since $F$ is locally Lipschitz continuous with $F'=W$ at these $T$, the ratio $c$ and~\eqref{eq:lambda} give, with $c'=\lambda c$,
\begin{equation}\label{eq:ode}
F'(T)\ \ge\ F(T)+T-c'O(T)\qquad\text{for almost every }T>0 .
\end{equation}
Also $F(0)=0$, and $F(T)\le T^2/2$ because $\bar Z\ge0$.

\emph{Bursts up to length $1$.} By~\eqref{eq:ode}, $(e^{-T}F(T))'\ge e^{-T}(T-c'T^2/2)$ for almost every $T\in(0,1)$. Integrating the locally Lipschitz continuous function $e^{-T}F(T)$,
\[
F(1)\ \ge\ \int_0^1e^{1-s}\Big(s-\frac{c's^2}2\Big)\dd s=(e-2)-c'\Big(e-\frac52\Big),
\]
since $\int_0^1e^{1-s}s\dd s=e-2$ and $\int_0^1e^{1-s}s^2\dd s=2e-5$.

\emph{Longer bursts.} Let $R(T)=(c'-1)T+\frac{c'}2-1$. For $T>1$, \eqref{eq:ode} reads $F'\ge F-(c'-1)T+\frac{c'}2=F-R+R'$, so $(F-R)'\ge F-R$ almost everywhere and
\begin{equation}\label{eq:grow}
F(T)\ \ge\ R(T)+a\,e^{T-1}\quad(T\ge1),\qquad a:=F(1)-R(1).
\end{equation}
As $R(1)=\frac{3c'}2-2$, the bound on $F(1)$ gives $a\ge e-(e-1)c'$. If $c'<\frac e{e-1}$, then $a>0$, and the right-hand side of~\eqref{eq:grow} exceeds $T^2/2$ for some finite $T$. This contradicts $F(T)\le T^2/2$. So $\lambda c=c'\ge\frac e{e-1}$, which is the claim.
\end{proof}

\begin{remark}
The argument uses bursts of bounded length only. A ratio $c$ on bursts is at least $1$, so $c'\ge1$ and $R(T)\ge R(1)\ge-\frac12$ for $T\ge1$. If $c'<\frac e{e-1}$, put $a_0=e-(e-1)c'$. The contradiction occurs as soon as $a_0e^{T-1}>\frac{T^2+1}2$, so the inequality $\cost\le c\cdot\OPT$ fails for a burst of length at most $T_1=O(1+\log(1/a_0))$.
\end{remark}

\begin{remark}
For family (b) and a fixed $\rho$, consider in the units of the proof the queue path $V$ with $V(0)=0$,
\[
V'(1-\rho V)=V+1-c(1+\rho)T\quad\text{on }\Big[0,\frac1{1+\rho}\Big],\qquad V=c-1\ \text{ afterwards},
\]
where $c=c(\rho)$ is chosen so that $V$ is continuous. A rule that follows $V$ during the burst and sends nothing to link~2 after it pays $\int_0^TV+T-V(T)+\rho V(T)^2/2$, and by differentiation this equals $c\cdot\OPT(u_T)$ for every $T$, because $\OPT(u_T)'=\min((1+\rho)T,1)$. Solved numerically, $c(\rho)=1.577,\ 1.481,\ 1.322,\ 1.145,\ 1.009$ for $\rho=0.01,\ 0.25,\ 1,\ 4,\ 100$, and in these cases $0\le V'\le1$ up to rounding, so the path is a routing. These numbers show how the ratio that can be reached on this family falls as the bursts become more intense. They are numerical values, and we do not claim that they are optimal for fixed $\rho$.
\end{remark}

\section{Fluid scheduling with rejection}\label{sec:sched}

Work arrives at a single machine at rate $u(t)$ and is divisible without limit. The machine processes at most $\nu$ units per time. Unprocessed work that has not been rejected costs $1$ per unit and time, and any part of it can be rejected at any time at cost $\delta$ per unit. An online algorithm knows $u$ up to the present, and the clairvoyant optimum knows all of $u$.

With $Z(t)$ the work rejected and $P(t)$ the work processed up to time $t$, the schedules of this model are exactly the relaxed routings of Section~\ref{sec:model}, with the same cost.

\begin{corollary}\label{cor:sched}
In this model the algorithm that rejects at rate~\eqref{eq:rule} and processes at rate $\nu$ whenever work is present costs at most $\frac e{e-1}$ times the optimum for every inflow. For every $\eps>0$, no online algorithm, deterministic or randomized, has a competitive ratio below $\frac e{e-1}-\eps$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:opt} the optimum over relaxed routings is $\OPT(u)$. The algorithm is the routing $r$, seen as a relaxed routing, so the first claim is Theorem~\ref{thm:upper}. The second claim is Theorem~\ref{thm:lower} for the relaxed problem.
\end{proof}

By Theorem~\ref{thm:opt} the optimum never needs to reject work after its arrival, and the algorithm does not do so either.

The corollary concerns divisible work, and only the unprocessed amount is charged. In the problem of~\cite{bunde} the jobs are indivisible, and for unit jobs with equal rejection costs the bounds known to us are those of Table~\ref{tab:bounds}. The corollary does not change them: neither the upper bound $2$ nor the lower bound $e/(e-1)$ for unit jobs follows from it or is improved by it.

\section{Formal verification and numerical checks}

\paragraph{Lean.}
Parts of the results are formalized in Lean~4 (v4.36.0-rc1) with Mathlib (revision \texttt{d875a8d}). The files are in the folder \texttt{laif/online-dynamic-system-optimum/lean} of \url{https://github.com/ssenge/LAIF}. The listed theorems use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The formal model has $\delta=1$, excess $1$ and $\nu=1/\rho>1$; the queue is the reflection~\eqref{eq:queue}, and the optimum is the infimum of the cost over all routings of finite cost. Checked are:
\begin{itemize}
\item \texttt{lower\_bound}: Theorem~\ref{thm:lower}(a) for deterministic online rules for the two links;
\item \texttt{lower\_bound\_random}: the same for randomized rules, given as a family of online rules indexed by a probability space, with a joint measurability condition on the path of the unending burst and integrable costs;
\item \texttt{nonvacuous\_lower} and \texttt{nonvacuous\_random}: the hypotheses of these two theorems can be satisfied, by a rule with ratio $16+4/(\nu-1)$ on the bursts;
\item \texttt{cohort\_cost}: the identity $\int_0^\ell\frac{e-e^a}{e-1}\dd a+\frac{e^\ell-1}{e-1}=\frac e{e-1}\ell$ from the proof of Theorem~\ref{thm:upper};
\item \texttt{weak\_duality}: for $p(t)=\int_t^H(-q)$ with $q\ge-1$ integrable and $0\le p\le1$ on $[0,H]$, every routing of finite cost costs at least $\int_0^Hp\,(u-\nu)$. This is a general lower bound on the optimum that the proofs above do not use.
\end{itemize}
Not formalized are Lemmas~\ref{lem:alive}, \ref{lem:queue}, \ref{lem:clock} and~\ref{lem:feasible}, Theorem~\ref{thm:opt}, Theorem~\ref{thm:upper} apart from the identity above, Theorem~\ref{thm:lower}(b), the relaxed problem, and Corollary~\ref{cor:sched}.

\paragraph{Numerical checks.}
The rule~\eqref{eq:rule} was evaluated on 67 piecewise constant inflows with $\nu=1$: bursts, bursts followed by a phase at capacity, two bursts with a phase below capacity between them, and random inflows that drop to zero. With time steps $0.02$ and $0.01$ the rate sent to link~2 stayed within the inflow in every step, and the largest ratio to the optimum was $1.575$, below $e/(e-1)\approx1.582$. On the same inflows, with time step $0.02$, the formula for $\OPT$ in Theorem~\ref{thm:opt} agreed with the value of a linear program for the discretized problem up to a relative difference below $10^{-12}$. These computations cover finitely many inflows and serve as a consistency check of the formulas.

\section{Limits and open questions}

The ratio $e/(e-1)$ is exact for two links, a point queue on the fast link, and ample capacity on the slow link. The rule uses the exact values of the capacity and the detour. The results concern the worst case over all inflows; for restricted classes, for example bursts of a fixed intensity, smaller ratios are possible, as the numerical values after Theorem~\ref{thm:lower} show.

Open are the best ratio for three or more parallel links with different detours and capacities, for a slow link with a queue of its own, and for general networks. For unit jobs with equal rejection costs the gap between $e/(e-1)$ and $2$ in~\cite{bunde} is not addressed here.

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}